\documentclass[11pt]{article}
\usepackage[margin=1.02in,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,xcolor}
\definecolor{ink}{RGB}{21,67,96}
\usepackage[colorlinks=true,urlcolor=ink,citecolor=ink,linkcolor=ink]{hyperref}
\newcommand{\St}{\mathcal S_b}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\ket}[1]{|#1\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}

\newtheorem{theorem}{Theorem}

\newcommand{\sect}[1]{\section*{\color{ink}#1}}
\hypersetup{pdftitle={Approximate stabilizer rank in pure-state ensembles of mixed magic states}}
\begin{document}
\thispagestyle{empty}
\noindent{\LARGE\bfseries Approximate stabilizer rank in pure-state\\[3pt] ensembles of mixed magic states}\par
\vspace{9pt}
\noindent\textbf{Abstract.}
Clifford circuits with stabilizer inputs admit efficient classical simulation. How quickly does the cost of representing a noisy input grow as one adds copies of a weak magic state? We allow a simulator to decompose the entire input into an ensemble of entangled pure states. For any fixed state outside the stabilizer polytope, we show that every exact positive ensemble of its tensor powers places all but exponentially small weight on vectors of exponential approximate stabilizer rank. For a prescribed subexponential rank bound and fixed nonzero error below one, the optimal decay rate of the exceptional weight is the minimum reverse relative entropy to the stabilizer polytope. The argument uses the Labib--Russo overlap bound and pure-state concentration. It leaves open whether a classical algorithm tailored to the circuit can efficiently sample its outputs.

\sect{1 \quad Introduction}
A mixed state has many physically indistinguishable preparations. For a classical simulator, these preparations can have very different costs. It can sample a single term of a probabilistic mixture, whereas a coherent superposition requires accounting for interference between terms. This distinction raises a question for noisy inputs. Can one choose the mixture so that a typical draw requires only a short stabilizer superposition?

Consider $n$ independently prepared qubits in the state
\[
  \rho_t=\tfrac12[I+t(X+Y+Z)],\qquad 0\le t\le 1/\sqrt{3}.
\]
At $t=1/3$, choosing the $+1$ eigenstate of $X$, $Y$ or $Z$ uniformly on each qubit gives an exact simulation of the preparation with one stabilizer vector per draw. Just above $1/3$, no mixture of single-qubit stabilizer states suffices. Yet the joint density operator admits many other ensembles. A sampled vector may entangle all $n$ qubits even though the density operator is a product.

\paragraph{Main result.}
For every fixed $t>1/3$ in this family and every fixed vector error $0\le\eta<1$, there are constants $c,d>0$ such that every exact positive ensemble satisfies
\[
  \Pr_{j\sim p}\!\left\{\chi_\eta(v_j)\le e^{cn}\right\}\le e^{-dn}
\]
for all sufficiently large $n$. Here $\chi_\eta$ counts the fewest stabilizer vectors needed to approximate the sampled vector to Euclidean error $\eta$. Even a simulator that keeps a purification of each draw faces this bound. The same conclusion holds for any fixed block state outside its stabilizer polytope.

For a subexponential budget of stabilizer terms, Theorem~\ref{th:main} gives the exact asymptotic rate at which the largest possible exceptional probability vanishes. Theorem~\ref{th:local} explains how measurements on individual blocks can detect the obstruction. Both results use the pure-state estimate in~\eqref{eq:input}.

A simulator that explicitly expands the sampled input would therefore have to handle exponentially many stabilizer terms on almost every draw. A simulator asked only for measurement outcomes can exploit the circuit and may never construct such a vector.

\newpage
\subsection*{1.1 \quad Ensemble weight and its decay rate}
Fix a block of $b$ qubits of dimension $D_0=2^b$. Let $\St$ be the convex hull of pure stabilizer projectors on one block. Write $\chi(v)$ for the smallest number of pure stabilizer vectors whose complex span contains $v$. Set
\[
 \chi_\eta(v)=\min_{\norm{v-u}_2\le\eta}\chi(u),\qquad \norm{v}_2=1 .
\]
The approximant $u$ need not be normalized. For a block state $\rho$, consider all exact decompositions
\[
 \rho^{\otimes n}=\sum_j p_j\Tr_{E_j}\ket{v_j}\langle v_j|,
 \quad p_j\ge0,\quad\sum_jp_j=1 .
\]
Each $v_j$ is a unit vector on the $n$ blocks and a finite qubit register $E_j$ of arbitrary size. The rank counts terms on the entire system, including $E_j$. For a prescribed budget $K_n$ and error $\eta_n$, define
\[
 W_n=\sup_{\text{exact ensembles}}\ \sum_{j:\,\chi_{\eta_n}(v_j)\le K_n}p_j.
\]
All logarithms are natural.

\begin{theorem}[Optimal ensemble weight]\label{th:main}
Assume~\eqref{eq:input}. If $K_n\ge1$, $\log K_n=o(n)$ and $0<\eta_n<1$ with $-\log[\eta_n(1-\eta_n^2)]=o(n)$, then
\begin{equation}
 \lim_{n\to\infty} -n^{-1}\log W_n
 = R(\rho):=\min_{\sigma\in\St}D(\sigma\Vert\rho).
 \label{eq:rate}
\end{equation}
Here $D(\sigma\Vert\rho)=\Tr\sigma(\log\sigma-\log\rho)$, infinite unless the support of $\sigma$ lies in that of $\rho$. We take $-\log 0=+\infty$.
\end{theorem}

Every fixed $0<\eta<1$ satisfies the hypothesis. When the rate is finite, approximate rank one already attains it. At $\eta=0$ the upper bound on weight still holds. The matching construction requires nonzero tolerance.

\subsection*{1.2 \quad A local Pauli test}
For each nonidentity Pauli word $P\in\{I,X,Y,Z\}^{\otimes b}$ write $r(\omega)_P=\Tr(P\omega)$. For real $w$ with $\norm{w}_1=1$, let $h(w)=\max_{\sigma\in\St}w\cdot r(\sigma)$. On each block independently choose $P$ with probability $|w_P|$ and multiply its measured eigenvalue by $\operatorname{sgn}w_P$ to obtain $Y_i$. The outcomes can be correlated.

\begin{theorem}[Local witness]\label{th:local}
Assume~\eqref{eq:input}. For fixed $b,w$ and $\delta>0$ there are $c,d>0$ such that, for all sufficiently large $n$, every unit vector $v$ of rank $\chi(v)\le e^{cn}$ satisfies
\[
 \Prob_v\left\{ n^{-1}\sum_iY_i\ge h(w)+\delta\right\}\le e^{-dn}.
\]
The constants are independent of the number of ancillary qubits.
\end{theorem}

For $\rho_t$ the test simply chooses $X,Y,Z$ uniformly. Its mean is $t$, whereas any single-qubit stabilizer mixture scores at most $1/3$. The theorem controls the upper tail even for coherent sums whose individual blocks have correlated measurement outcomes.

\newpage
\sect{2 \quad Proof strategy}

\paragraph{From local measurements to rank.}
Suppose vectors of subexponential rank could have an average block state that stays outside the stabilizer polytope in the limit. Choose an extremal such state. Among the measurement records on half the blocks, one can find a record for which the rest score near the extremum with high probability. Extremality then pins down the bias of a Pauli measurement on a typical remaining block, even after conditioning on further outcomes of sufficient probability. The key step is to use the \emph{probabilities} of these outcomes as vector amplitudes. The resulting vector has at most the square of the original rank, yet has too much overlap with a tensor power of a pure nonstabilizer qubit. A second split converts the resulting constraint on means into Theorem~\ref{th:local}.

\paragraph{From rank to ensemble weight.}
A test that accepts every low-rank vector with high probability bounds how much weight such vectors can carry in a positive ensemble. Tomography on a small fraction of the blocks selects a test on the rest. The error exponent comes from asking how often $\rho^{\otimes n}$ can pass a test designed to accept a stabilizer mixture $\sigma$, which explains the order $D(\sigma\Vert\rho)$. For the matching construction, a spectral projection embeds almost all of a stabilizer ensemble into $\rho^{\otimes n}$ at the corresponding weight.

\subsection*{2.1 \quad Pure-state input}
For each fixed $q=(p,1-p)$ with $0<p<1$, $p\ne1/2$, put $s=\norm{q}_2^2$. The estimate used in both theorems is that there is $\gamma>0$ such that for all large $m$ and every $m$-qubit vector $u$,
\begin{equation}
 |\langle q^{\otimes m},u\rangle|^2
 \le s^m\norm{u}_2^2\,\chi(u)e^{-\gamma m}. \label{eq:input}
\end{equation}
The estimate follows from the CCZ overlap estimate in Labib--Russo \cite[Thm.~1]{LR}, using pure-state concentration \cite{RL} as in Gamboa Salazar \cite[Sec.~7]{GS}. The normalized vector $q/\sqrt{s}$ is a pure nonstabilizer. A fixed-size stabilizer instrument on $\ell$ copies gives an exact $\mathrm{CCZ}\ket{+}^{\otimes3}$ state with probability $\pi>0$. Apply it on disjoint groups, refining all discards by basis measurements. On each fine branch $y$ with $j$ successes the ideal output $a_y$ is proportional to $j$ CCZ states or zero. The comparison output $u_y$ has rank at most $\chi(u)$, since each fine operation maps any stabilizer vector to a scaled stabilizer or zero. Writing $\theta=2^{-0.013612}$, the overlap bound and Cauchy--Schwarz give
\begin{align*}
 \frac{|\langle q^{\otimes m},u\rangle|^2}{s^m}
 &=\Big|\sum_y\langle a_y,u_y\rangle\Big|^2\\
 &\le\chi(u)\Big(\sum_y\norm{a_y}^2\theta^{j(y)}\Big)\sum_y\norm{u_y}^2\\
 &=\chi(u)(1-\pi+\pi\theta)^{\lfloor m/\ell\rfloor}\norm{u}^2 .
\end{align*}
The final equality uses independence of the ideal trials and completeness of the instrument. Concentration is applied only to the auxiliary pure qubit $q/\sqrt s$. No distillation protocol for the mixed input is assumed.

\newpage
\sect{3 \quad Proof of the local witness theorem}
\subsection*{3.1 \quad Extremal block marginals}
Write $r_i$ for the Pauli coordinates of the reduced state of block $i$. Let $C$ be the set of all subsequential limits of the averages $n^{-1}\sum_i r_i$ for sequences with $n\to\infty$ and $\log\chi(v)=o(n)$. This is compact by diagonal selection in a bounded finite-dimensional space. It contains $r(\St)$ by taking products in prescribed proportions. Relabelling a linear fraction of blocks as the marked set preserves the subexponential condition, as the remaining blocks become ancillas.

Suppose $C$ contains a point outside $r(\St)$. Choose a separating functional $w_0$ so that for small $\lambda>0$ the maximum of $w_0\cdot r+\lambda\norm r^2$ over $C$ exceeds its maximum over $r(\St)$. At a maximizing point $r_*$ the gradient is nonzero (a zero gradient would give a global minimum). Normalizing the gradient in $\ell_1$ gives $w$, and expansion yields, for some $\mu>0$,
\[
 w\cdot r+\mu\norm{r-r_*}^2\le M:=w\cdot r_*\qquad(r\in C).
\]
In particular $M>h(w)$. For every subexponential-rank sequence we claim the stronger, blockwise bound
\begin{equation}
 n^{-1}\sum_i(w\cdot r_i+\mu\norm{r_i-r_*}^2)\le M+o(1). \label{eq:ext}
\end{equation}
Indeed, a fixed violation would give a positive fraction of individually violating blocks by boundedness. A fixed fine finite cover gives a positive fraction in one small ball whose average still violates the inequality by continuity. A convergent subsequence of these averages contradicts the definition of $C$. This argument applies uniformly to any family with a common subexponential rank bound and linearly many remaining blocks, by selecting a violating sequence if needed.

Some Pauli $P$ satisfies $0<|(r_*)_P|<1$. Otherwise all nonzero coordinates are $\pm1$. The signed Paulis attaining expectation one fix the support, commute and close under multiplication. The Pauli expansion then gives the normalized projector onto their common code, a stabilizer mixture. Set $p=(1+(r_*)_P)/2$ and take $q,s,\gamma$ from~\eqref{eq:input}.

\subsection*{3.2 \quad Conditioning on half the blocks}
Take a sequence of vectors on $N$ marked blocks with average tending to $r_*$ and $\log\chi=o(N)$. Fix a small constant $\epsilon>0$. Write $\bar Y_S=|S|^{-1}\sum_{i\in S}Y_i$. Randomly split into halves $U,V$ of sizes differing by at most one. If both halves undergo the $w$ test then
$\Prob(|\bar Y_U-\bar Y_V|>\epsilon)\le 2e^{-\Omega(\epsilon^2N)}$.
To see this, measure first and split the resulting string uniformly, using sampling without replacement. Since $\E\bar Y_U=M+o(1)$ and scores are bounded, $\bar Y_U\ge M-\epsilon$ has probability bounded below. Conditional on this event, the probability that $\bar Y_V<M-2\epsilon$ is exponentially small. Hence some split and complete record on $U$ yield a conditional pure state $z$ with
\[
 \Prob_z(\bar Y_V<M-2\epsilon)\le e^{-\beta N}
\]
for some $\beta>0$. Keep the measured systems as ancillas. Each Pauli projection preserves or lowers stabilizer rank, and $V$ is still unmeasured.

\newpage
\subsection*{3.3 \quad From probabilities to amplitudes}
Choose $m=\lfloor\alpha N\rfloor$ with $4\alpha<\beta/2$ and $2m/|V|<\epsilon$. On any ordered list of $j\le m$ distinct blocks of $V$, measure $P$. Consider a history of conditional probability at least $e^{-4m}$ given that list and $z$. On the remaining set $R$ the chance of $\bar Y_R<M-3\epsilon$ is at most $e^{4m-\beta N}$. Indeed, before conditioning, even perfect scores on the removed blocks could not restore the full average to $M-2\epsilon$ on this event. Changing their measurement leaves the unconditional law on $R$ unchanged. Conditioning costs at most $e^{4m}$.

By~\eqref{eq:ext}, the average of $\norm{r_i-r_*}^2$ on $R$ is at most $(3\epsilon+o(1))/\mu$ after any such history. Let $q_i$ be the conditional distribution of $P$ on block $i$. For uniform $i\in R$, continuity and Cauchy--Schwarz give
\[
 \E_i\norm{q_i}^2\le s+\xi,\qquad \E_i(q_i\cdot q)\ge s-\xi .
\]
Here $\xi>0$ may be made arbitrarily small by first choosing $\epsilon$, then $\alpha$, then taking $N$ large.

For an ordered list $J$ of $j$ distinct blocks sampled uniformly without replacement, let $p_J$ be the probability table of their $P$ outcomes on $z$. Define $B_j=\E_J\norm{p_J}^2$ and $C_j=\E_J\langle p_J,q^{\otimes j}\rangle$. Both start at one. Expanding $p_{Ji}(xa)=p_J(x)q_i(a\mid J,x)$ gives
\[
 B_{j+1}\le(s+\xi)B_j+e^{-4m},\qquad
 C_{j+1}\ge(s-\xi)C_j-e^{-4m}.
\]
For fixed $J$ the discarded histories contribute at most $e^{-4m}$ to each previous sum by bounding one factor $p_J(x)$ and summing the other probability vector. Choose $1/3<s-\xi<s+\xi<1$. Geometric summation gives $B_m\le2(s+\xi)^m$ and $C_m\ge(s-\xi)^m/2$ for large $m$.

For a fixed list $J$, use a Clifford on each selected block to rotate $P$ to a single $Z$. With $x$ marking these qubits and $y$ all others, write the rotated $z$ as $\sum_{x,y}a_{xy}\ket{x,y}$. Contract it with its complex conjugate by unnormalized Bell bras on the two $y$ registers and equality decoders $\ket0\langle00|+\ket1\langle11|$ on corresponding $x$ qubits. This gives $\sum_x(\sum_y |a_{xy}|^2)\ket x$. Each pair of stabilizers contracts to a scaled stabilizer or zero, so $\chi(p_J)\le\chi(z)^2$. This algebraic identity never contracts an approximate input. By~\eqref{eq:input} and Cauchy--Schwarz,
\[
 \frac18\left(\frac{(s-\xi)^2}{s(s+\xi)}\right)^m
 \le \frac{C_m^2}{s^m B_m}\le \chi(z)^2 e^{-\gamma m}.
\]
Choose $\xi$ so the base on the left exceeds $e^{-\gamma/2}$. This contradicts $\log\chi(z)=o(m)$ and proves $C=r(\St)$.

\paragraph{From the mean to the tail.}
Failure of Theorem~\ref{th:local} gives a subexponential-rank sequence with high-score probability $e^{-o(n)}$ by taking $c=d\to0$. Randomly splitting again, the first half scores at least $h(w)+3\delta/4$ with probability $e^{-o(n)}$, while this event together with second-half score below $h(w)+\delta/2$ is exponentially unlikely. By averaging, some first-half record gives conditional mean score at least $h(w)+\delta/2-o(1)$ on the second half. Its rank is still subexponential. Taking a subsequence contradicts $C=r(\St)$ and proves the theorem.

\newpage
\sect{4 \quad Proof of the ensemble exponent}
\subsection*{4.1 \quad Testing against low-rank vectors}
We prove~\eqref{eq:rate} without assuming that a minimizing $\sigma$ commutes with $\rho$. For any $0<r<R(\rho)$ we construct effects $B_n$ satisfying, for every unit vector $v$,
\begin{equation}
 \Tr B_n\rho^{\otimes n}\le e^{-nr},\qquad
 \langle v|B_n\otimes I|v\rangle\ge1-e^{-\Omega(n)}
 \quad(\chi(v)\le K_n). \label{eq:reverse}
\end{equation}
These tests are unrestricted quantum effects. Lami~\cite[Cor.~11]{La} considers a stabilizer null hypothesis. Here the null includes coherent sums of subexponentially many stabilizers, and we cannot assume closure under arbitrary tensor products.

\paragraph{Tests for a neighborhood.}
Choose $r'>r$ below $R(\rho)$ and $0<\lambda<1$ with $(1-\lambda)r'>r$. For each $\sigma\in\St$ there are tests $T_{\sigma,k}$ on $k$ blocks with false acceptance under $\rho^{\otimes k}$ at most $e^{-kr'}$ and rejection exponentially small uniformly for i.i.d.\ states in an open neighborhood of $\sigma$. For small $0<s<1$,
\[
 e^{sr'}\Tr\sigma^{1-s}\rho^s<1
\]
by the one-sided derivative at zero if $\mathrm{supp}\,\sigma\subseteq\mathrm{supp}\,\rho$, and by the limit $\Tr\sigma\Pi_{\mathrm{supp}\rho}<1$ otherwise. Replace $\sigma$ by a full-rank $\omega=(1-u)\sigma+u I/D_0$ for small $u>0$, maintaining the bound below $e^{-a}$ for some fixed $a>0$. Let $T$ project onto the positive spectrum of $\omega^{\otimes k}-e^{kr'}\rho^{\otimes k}$. The trace inequality of Audenaert et al.~\cite{Au} gives
\[
 \Tr[(I-T)\omega^{\otimes k}]+e^{kr'}\Tr[T\rho^{\otimes k}]
 \le (e^{sr'}\Tr\omega^{1-s}\rho^s)^k\le e^{-ak}.
\] Take $u$ small enough that $(1-u)^{-1}<e^{a/2}$. Throughout a neighborhood of $\sigma$, $\tau\le e^{a/2}\omega$, so rejection under $\tau^{\otimes k}$ is at most $e^{-ak/2}$.

\paragraph{Choosing the test.}
Randomly permute the blocks. Use $l=\lfloor\lambda n\rfloor$ for tomography by choosing one nonidentity Pauli uniformly per block and reporting its signed result. Average the vectors $(4^b-1)Y_i e_{P_i}$, where $Y_i$ is the outcome and $e_{P_i}$ the coordinate vector for the chosen Pauli. Cover $r(\St)$ by finitely many balls of radii $h_i>0$ whose concentric triple balls on physical states lie in the above neighborhoods. If the estimate lies in any double ball, choose the first such index and apply its test to $k=n-l$ untouched blocks. Otherwise reject. Independence on $\rho^{\otimes n}$ proves the first bound of~\eqref{eq:reverse}.

On low-rank vectors, the probability of missing all double balls is exponentially small. Indeed the estimates lie in a fixed compact box, and its part outside the double balls is separated pointwise from $r(\St)$ by strict linear inequalities. A finite subcover suffices. For each such direction, the bounded tomography scores satisfy Theorem~\ref{th:local} with the same mean functional. The last step of Section~3.3 uses only the mean functional, bounded range and rank preservation under conditioning. All three hold for these Pauli scores. Here $l$ is linear and other blocks count as ancillas.

\newpage
\subsection*{4.2 \quad Controlling correlations}
It remains to bound the event of choosing a test and then failing it. On any i.i.d.\ input $\tau^{\otimes n}$ this probability is exponentially small uniformly in $\tau$. Except with exponentially small probability the estimate is within $\min_i h_i$ of the true vector by bounded independent concentration. The selected triple ball then contains the true vector, and the remaining i.i.d.\ sample is independent of tomography.

The joint event of selection and failure is represented by a positive operator. After permutation averaging, any input state is dominated by $\binom{n+D_0^2-1}{D_0^2-1}$ times a mixture of i.i.d.\ states \cite{CKR}. Indeed its canonical purification, the vectorized positive square root, is symmetric on paired blocks. Its projector is bounded by the symmetric projector, which equals its dimension times the Haar average of tensor powers of pure projectors. Trace out the purifying halves. This polynomial factor preserves exponential decay. The argument bounds joint failure uniformly over all states in the mixture, including those outside the polytope. This proves~\eqref{eq:reverse}.

If $\chi_{\eta_n}(v)\le K_n$, applying $\sqrt{I-B_n}$ with ancillary identity gives
$\langle v|B_n\otimes I|v\rangle\ge 1-(\eta_n+2e^{-\Omega(n)})^2$. Since $1-\eta_n^2=e^{-o(n)}$, positivity and~\eqref{eq:reverse} imply $W_n\le e^{-nr+o(n)}$. Take $r$ up to $R(\rho)$, including arbitrarily large finite $r$ when the latter is infinite. For $R=0$ the upper bound on weight is trivial.

\subsection*{4.3 \quad A matching ensemble}
For finite $R$ choose a minimizing $\sigma$ and fix $r>R$. Restrict to the support of $\rho^{\otimes n}$ and pinch $\sigma^{\otimes n}$ in the spectral projections of $\rho^{\otimes n}$, obtaining $\bar\sigma_n$. The number of distinct eigenvalues of $\rho^{\otimes n}$ is at most $v_n=(n+1)^{D_0}$. Let $P$ project onto $\bar\sigma_n\le e^{nr}\rho^{\otimes n}$ in their common eigenbasis. For $0<s\le1$,
\[
 \Tr (I-P)\sigma^{\otimes n}
 \le e^{-nsr}\Tr\bar\sigma_n^{1+s}(\rho^{\otimes n})^{-s}
 \le (e^{-sr}\Tr\sigma^{1+s}\rho^{-s})^n .
\]
The second bound is Jensen for the operator convex power $1+s$ under pinching. Equivalently apply scalar Jensen on each common eigenvector. The base is below one for small $s$ by the derivative $R-r<0$. Pinching gives $\sigma^{\otimes n}\le v_n\bar\sigma_n$ by Cauchy--Schwarz across spectral blocks, whence
\[
 \rho^{\otimes n}\ \ge\ v_n^{-1}e^{-nr} P\sigma^{\otimes n}P .
\]
Decompose $\sigma^{\otimes n}$ into stabilizer products $\phi$. Their mean loss $1-\norm{P\phi}^2$ is exponentially small. Except for vanishing weight, the loss is at most $\eta_n^2$ by Markov's inequality and $\eta_n^2=e^{-o(n)}$. For each such term, put $a=\norm{P\phi}$. The rank-one approximant $a\phi$ satisfies
\[
 \norm{P\phi/a-a\phi}^2=1-a^2\le\eta_n^2.
\]
The projected term retains a fraction $a^2$ of its weight before the common rescaling. Their total retained weight before rescaling is $1-o(1)$ by the mean loss bound. Decompose the positive remainder arbitrarily. This gives $W_n\ge v_n^{-1}e^{-nr}(1-o(1))$. Letting $r$ decrease to $R$ proves~\eqref{eq:rate}.

\newpage
\sect{5 \quad Consequences for simulation}
For $\rho_t=(I+t(X+Y+Z))/2$ with $1/3<t<1/\sqrt3$, cyclically averaging the Pauli axes is a Clifford channel fixing $\rho_t$. Relative entropy decreases under this channel, so the minimizer may be taken on the diagonal. There the problem is binary and the nearest allowed parameter is $1/3$. Thus
\[
 R(\rho_t)= q\log(q/p)+(1-q)\log((1-q)/(1-p)),
 \qquad q=\frac{1+1/\sqrt3}{2},\quad p=\frac{1+\sqrt3t}{2}.
\]
At $t=0.35$ the rate is about $0.0006471$ nats per copy. At $t=1/3$ the state is a uniform mixture of the three positive Pauli eigenstates, so $W_n=1$. For $t=1/3+\delta$ the rate expands as $9\delta^2/4+O(\delta^3)$, with the large-$n$ limit taken first. This rate quantifies exceptional weight. The rank exponent $c$ in Theorem~\ref{th:local} is a separate constant.

\paragraph{Imperfect ensembles.}
For $\rho\notin\St$, choose a threshold strictly between $h(w)$ and $w\cdot r(\rho)$ for a separating $w$. The resulting high-score effect $A$ has $\Tr A\rho^{\otimes n}\ge1-e^{-dn}$ by independent concentration, reducing $d$ if necessary. On any branch with $\chi_\eta(v)\le e^{cn}$,
$\norm{\sqrt A v}\le\eta+(1+\eta)e^{-dn/2}$, with identities on ancillas implicit. Thus even for an ensemble average within trace distance $\zeta$ of the target its low-rank weight is at most
\[
 \frac{\zeta+e^{-dn}}{1-[\eta+(1+\eta)e^{-dn/2}]^2}
\]
when the denominator is positive. Setting $\zeta=0$ yields the claim in the introduction.

\paragraph{Signed representations.}
For the high-score test $A$ above, every pair of normalized vectors of rank at most $e^{cn}$ satisfies
$|\langle u|A\otimes I|v\rangle|\le e^{-dn}$ by Cauchy--Schwarz. Thus a sum of reduced dyads with coefficients $a_j$ predicting this test to additive error $\zeta<1$ must have
$\sum_j|a_j|\ge (1-\zeta-e^{-dn})e^{dn}$.
This bounds coefficient cost. The test itself is easy to sample on a product input. Neither a general sampling lower bound nor a distillation threshold follows.

\paragraph{Contributions and disclosure.}
Genyue Liu initiated and sustained the investigation into whether weak magic states admit efficient classical simulation, and suggested broad directions for exploration. OpenAI ChatGPT developed the arguments, wrote the manuscript and ran finite numerical checks. The proofs await independent verification.


\begingroup\small
\begin{thebibliography}{9}
\setlength{\itemsep}{2pt}
\bibitem{LR} F. Labib and V. Russo, \emph{Exponential lower bounds on approximate stabilizer rank from planar tensor stability}, \href{https://arxiv.org/abs/2612.22763}{arXiv:2612.22763} (2026).
\bibitem{RL} J. Rizzo and L. Leone, \emph{Universal magic state concentration}, \href{https://arxiv.org/abs/2608.13376}{arXiv:2608.13376} (2026).
\bibitem{GS} D. F. Gamboa Salazar, \emph{A fixed-error criterion for exponential approximate stabilizer rank}, \href{https://hexagonmath.org/pdf/2612.04009v1}{Hexagon 2612.04009v1} (2026).
\bibitem{La} L. Lami, \emph{Generalised quantum Sanov theorem revisited}, \href{https://arxiv.org/abs/2510.06340}{arXiv:2510.06340} (2025).
\bibitem{Au} K. M. R. Audenaert et al., \emph{The quantum Chernoff bound}, \href{https://arxiv.org/abs/quant-ph/0610027}{arXiv:quant-ph/0610027} (2006).
\bibitem{CKR} M. Christandl, R. K\"onig and R. Renner, \emph{Postselection technique for quantum channels with applications to quantum cryptography}, \href{https://arxiv.org/abs/0809.3019}{arXiv:0809.3019} (2009).
\end{thebibliography}
\endgroup
\end{document}